\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,67,112}
\definecolor{clay}{RGB}{165,68,21}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\G}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathcal H}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dn}{\dd\nu}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[2]
\title{The KPZ fixed point for finite-range\\ asymmetric exclusion}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove convergence to the KPZ fixed point for one-dimensional
exclusion with any fixed finite-range jump kernel of nonzero drift
whose support generates the integers. The initial law can be Bernoulli
at any density in $(0,1)$, or a change of this law with uniformly
integrable densities and a convergent initial profile. After interpolation,
convergence holds locally uniformly in space and time, including time
zero. We compare the probabilities of passing collections of height
thresholds, integrated over the vertical origin. Adding symmetric
nearest-neighbour jumps measures a product of two gradients across
the same swap. A short order-preserving coupling on an auxiliary set
of kernels converts this information into control of all local
gradient products, one Taylor coefficient at a time. A bound on the
total mass lost at the thresholds allows the comparison to apply to
extrema over a growing space-time grid.
\end{abstract}

\section{Introduction}

A particle at $i\in\Z$ attempts to jump to $i+k$ at rate $p_k$.
It succeeds if the destination is vacant. In particular, a particle
can jump over other particles. At density $\rho$, the stationary flux
is $\rho(1-\rho)\sum_k k p_k$. Thus kernels of the same drift have
the same flux at every density. Do they also have the same limiting
fluctuations along a characteristic?

We answer this question for fixed finite-range kernels and initial
laws close to equilibrium. The limiting field is the KPZ fixed point
of Matetski, Quastel and Remenik \cite{MQR}, in its directed landscape
representation \cite{DOV,NQR}. Already the kernel $p_2=p_3=1/5$,
with no other jumps, illustrates the issue. It has drift one, admits
overtaking, and has no nearest-neighbour moves. The proof will use
a height order on a different set of kernels and analyticity in the
rates to reach examples like this one.

\subsection{Model and result}
Assume that $p_k\ge0$ for $k\in\Z\setminus\{0\}$, only finitely many
$p_k$ are nonzero, and
\begin{equation}\label{eq:rates}
 \gcd\{|k|:p_k>0\}=1,\qquad \sum_k k p_k=1 .
\end{equation}
For nonzero drift $d$ one first reflects space if $d<0$ and divides
the rates by $|d|$. Time $u$ below then corresponds to time $u/|d|$
in the original process. The gcd condition excludes evolution on
separate residue classes.

Write $\eta_i(u)\in\{0,1\}$ for the occupations and define the height by
\[
 h_0(0)=0,\qquad h_u(i)-h_u(i-1)=\eta_i(u).
\]
A jump from $i$ to $j>i$ lowers the height by one at the cuts
$i,\ldots,j-1$, and the reverse jump raises it there. Extend heights
linearly in space. For $0<\rho<1$, set
\[
 \chi=\rho(1-\rho),\quad \alpha=1-2\rho,\quad
 \sigma=\tfrac12(1-\alpha^2)^{2/3},\quad b=2(1-\alpha^2)^{1/3}.
\]
For $t\ge0$, $x\in\R$ and scale $n\to\infty$, define
\begin{equation}\label{eq:scaling}
 u=2n^3t,\qquad i=\alpha u+bn^2x,\qquad
 X_n(t,x)=\frac{h_u(i)-\rho i+\chi u}{\sigma n}.
\end{equation}
Let $\widehat X_n$ interpolate $X_n$ linearly in $t$ between successive
integer values of $u$, at fixed $x$. Use the topology of uniform
convergence on compact sets on both $\cY=C(\R)$ and
$\cX=C([0,\infty)\times\R)$.

For a continuous $f$ of at most linear growth and a standard directed
landscape $\LL$, write
\begin{equation}\label{eq:fp}
 \Hh(f,\LL)(0,x)=f(x),\qquad
 \Hh(f,\LL)(t,x)=\sup_{y\in\R}\{f(y)+\LL(y,0;x,t)\},\quad t>0.
\end{equation}
The representation follows from \cite[Corollary 4.2]{NQR}.
This is a continuous field. Indeed, the parabolic bound of
\cite[Corollary 10.7]{DOV} bounds the error from $-(y-x)^2/t$ by
$C_T t^{1/3}(1+|\log t|+\log(2+|y|))^2$ for bounded $x$ and $0<t\le T$,
with an almost surely finite random constant. Maximizers stay bounded
and approach $x$ uniformly on compacts as $t\downarrow0$. Comparing
with $y=x$ gives continuity at zero.

\begin{theorem}\label{thm:main}
Suppose \eqref{eq:rates} holds. Let $\pi_\rho$ be the Bernoulli
product law of density $\rho$ on $\{0,1\}^{\Z}$. Start the process
independently of its clocks with law $r_n\dd\pi_\rho$, where
\begin{equation}\label{eq:UI}
 \lim_{M\to\infty}\sup_n\int_{\{r_n>M\}} r_n\dd\pi_\rho=0 .
\end{equation}
If $Y_n=X_n(0,\cdot)\Rightarrow f$ in $\cY$, then
\[
        \widehat X_n\ \Rightarrow\ \Hh(f,\LL)\quad\text{in }\cX,
\]
where $\LL$ is independent of $f$. On every compact rectangle,
$\|X_n-\widehat X_n\|_\infty\to0$ in probability.
For $r_n=1$, the input limit is two-sided Brownian motion $B$ of
variance parameter $2$, with $B(0)=0$. In general the law of $f$
is absolutely continuous with respect to that of $B$.
\end{theorem}

Uniform $L^2(\pi_\rho)$ bounds suffice for \eqref{eq:UI}.
The densities can depend on individual occupations even if that
information disappears from the limiting initial profile. For example,
conditioning on $\eta_0(0)=1$ leaves the Brownian limit unchanged.

There is a useful statement about the randomness left after revealing
the initial configuration. Give the space $\mathcal P(\cX)$ of probability
measures the weak topology and set
\[
 K_n=\Law(\widehat X_n\mid\eta(0)),\qquad
 K(f)=\Law_{\LL}(\Hh(f,\LL)).
\]
\begin{theorem}\label{thm:kernel}
Under the assumptions of \cref{thm:main},
$(Y_n,K_n)\Rightarrow(f,K(f))$ in $\cY\times\mathcal P(\cX)$.
In particular, any fixed number of runs from the same input with
independent clocks converge jointly with that input to runs driven
by independent landscapes.
\end{theorem}

\subsection{Prior work}
Quastel and Valk\'o \cite{QV,QVnote} compared diffusivities of
finite-range exclusion processes with that of TASEP, obtaining
bounds on the Laplace transform and a pointwise upper bound.
Quastel and Sarkar \cite{QS} compared transition probabilities at
fixed drift. Their Theorem 2.2(1) claimed fixed-time convergence for
finite-range exclusion with initial densities satisfying
$\varepsilon^{1/4}\|f_{0,\varepsilon}\|_{L^2(\nu_\varepsilon)}\to0$
relative to the half-density walk times scaled counting measure on
the vertical origin, as in their (2.6)--(2.7). A missing shift in
(5.14) leaves an order-one comparison error \cite{withdraw}.
The corrigendum \cite{corr} retains tightness for non-nearest-neighbour
exclusion and convergence for vanishing perturbations of TASEP.
See also \cite[Section 5.4]{ICM}.

Dauvergne and Zhang \cite[Theorems 7.6 and 7.7]{DZ} treat kernels
of uniformly bounded range tending to TASEP, including several
inputs with common clocks. We treat fixed kernels, anchor the height
at zero and assume \eqref{eq:UI}. Our joint result uses independent
clocks for the same input.

On the nearest-neighbour line, Aggarwal, Corwin and Hegde
\cite[Theorem 2.10]{ACH} proved convergence for general initial
profiles at countably many fixed times under the basic coupling.
For stationary data we use the current tails of Landon and Sosoe
\cite[Theorem 2.4]{LS} to control the intervals between observations.

\subsection{How the comparison works}
The sector estimate for mean-zero exclusion goes back to Lin Xu
and Varadhan \cite[Lemma 5.2]{Var}. We prove a local version of
the height estimate in \cite[Lemma 4.2 and Appendix F]{QS}.
The problem is to make a bounded comparison error vanish. Consider the expected minimum $F_n$ of a collection
of centred, rescaled heights minus thresholds. Translating the vertical
origin and integrating turns a conjunction of increasing tests into
this minimum. At a time between tests let $f_s$ and $g_s$ be the
conditional probabilities of passing the past and future tests,
respectively, given the current height. A derivative of $F_n$ pairs
$f_s$ with a generator applied to $g_s$.

Adding symmetric nearest-neighbour noise gives the negative of a
multiple of the integrated product $A_{2,n}$ of the two differences
across the \emph{same} adjacent swap. On the nearest-neighbour
line the limit of $F_n$ is independent of the amount of this noise.
Uniform holomorphic bounds therefore force $A_{2,n}\to0$ there.
A general rate derivative needs products $A_{m,n}$ of differences
between the two extreme arrangements of a block of $m$ sites.
The two factors can change across different swaps.

We construct an order-preserving coupling on a set of rates with
interior. In arbitrarily short time $\delta$, a single adjacent
discrepancy can grow into both extremes of a prescribed block.
Accounting for exterior jumps of range $R$ gives a bound on
subsequential limits,
\[
 0\le A_m\le C_{m,\delta}A_2+
       \sum_{j\ge1}(C_m\delta)^j A_{m+2Rj}.
\]
The cost $C_{m,\delta}$ can diverge rapidly. We first use the
inequality on the nearest-neighbour line, then successively on
each Taylor coefficient transverse to that line. At every step
the coefficient of $A_2$ vanishes before we send $\delta$ to zero.
Analytic continuation then reaches every kernel in \eqref{eq:rates}.

To obtain space-time convergence we let the number of tests grow.
The total loss at successive tests is the mass of paths that pass
the first test and fail at least one later test. This gives an
energy bound independent of the number of tests. Applying the
comparison to extrema on small rectangles will yield tightness.

{\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.7em}}
\makeatother
\tableofcontents}

\section{Two runs and the nearest-neighbour limit}\label{sec:nearest}

Until the last section the input has law $\pi_\rho$. Start two
runs from this same configuration, independently given the input.
Put the first on the negative half-line of time, running it for
duration $|t|$ in rescaled units, and the second on the positive
half-line. Write $Z_n(t,x)$ for this field, using \eqref{eq:scaling}
with $|t|$ on both branches, and $\widehat Z_n$ for its time
interpolation. Let $Z$ be the analogous field made from
$\Hh(B,\LL^-)$ and $\Hh(B,\LL^+)$ with $B,\LL^-,\LL^+$ independent.

We use the following observation arrays. For each $n$, take a
nonempty finite family of triples $(t_j,x_j,a_j)$ in a fixed compact
subset of $\R^3$, including a triple with $(t_j,x_j)=(0,0)$.
Require
\[
 s_j=2n^3 t_j\in\Z,\qquad
 i_j=\alpha |s_j|+bn^2x_j\in\Z.
\]
The triples, including the threshold at the origin, may depend on
$n$. Assume their sets converge in Hausdorff distance to a compact
set $S$. For a common sign $\epsilon\in\{1,-1\}$ define
\begin{equation}\label{eq:min}
 M_n=\min_j\{\epsilon Z_n(t_j,x_j)-a_j\},\qquad
 M=\min_{(t,x,a)\in S}\{\epsilon Z(t,x)-a\}.
\end{equation}
The main comparison will prove $\E_p M_n\to\E M$. We first do
this on the line
\[
 p^{(v)}_1=1+v,\qquad p^{(v)}_{-1}=v,\qquad
 p^{(v)}_k=0\quad(|k|>1),\qquad v>0 .
\]

\begin{lemma}\label[lemma]{lem:mesh}
For any fixed kernel and compact rectangle $D\subset\R^2$,
$\sup_D|Z_n-\widehat Z_n|\to0$ in $L^q$ for every finite $q\ge1$.
\end{lemma}
\begin{proof}
Within a microscopic unit of time, the characteristic moves by
at most one lattice unit. At a fixed cut, the number of attempted
jumps across it in that interval is Poisson of mean
$\sum_k |k|p_k$. The spatial slopes are in $[0,1]$. It follows
that the difference in question is bounded by $C/n$ times one
plus the maximum of such counts over $O_D(n^6)$ cut and interval
pairs, allowing all cuts and times within distance $O_D(n^3)$
of zero. The maximum has $L^q$ norm $O_{D,q}(\log(2+n))$ by a
union bound and the exponential moment of each count.
\end{proof}

\begin{proposition}\label[proposition]{prop:nearest}
For every $v>0$, $\widehat Z_n\Rightarrow Z$ locally uniformly
on $\R^2$ under $p^{(v)}$, and $\sup_D|\widehat Z_n|$ is bounded
in $L^q$ for every compact rectangle $D$ and every finite $q\ge1$.
In particular $\E_{p^{(v)}} M_n\to\E M$.
\end{proposition}
\begin{proof}
We first check the normalization for \cite[Definition 2.3]{ACH}.
Their particle height is $-h$, their asymmetry parameter is
$q_0=v/(1+v)$, and rates $1,q_0$ run for time $u/(1-q_0)$
produce our rates run for time $u$. Their scale parameter is
$n^{-3}$, their speed is $\alpha$, and their space and height
constants are $b,\sigma$. Since
\[
 \mu(\alpha)=(1-\alpha)^2/4=\chi-\rho\alpha,\qquad
 \mu'(\alpha)=-\rho ,
\]
their centred height is precisely \eqref{eq:scaling}.

By the invariance principle, $Y_n\Rightarrow B$, since
$\chi b/\sigma^2=2$. Also
$W_n=\sup_x |Y_n(x)|/(1+|x|)$ is tight. Indeed, the second-moment
maximal inequality on $|x|\le2^j$ bounds the probability of a
maximum exceeding $A2^j$ by $C2^{-j}/A^2$ for $j\ge0$.
From any subsequence we may extract and couple $(Y_n,W_n)$ to
converge almost surely. For each convergent realization,
$\sup_n W_n<\infty$ and $Y_n(0)=0$. Local uniform convergence
implies local hypograph convergence. Thus \cite[Assumption 2.9
and Theorem 2.10]{ACH} apply conditionally to each deterministic
sequence of inputs, translating the start time by a constant if
needed. The two conditional laws form a product. Integration over
the coupling proves joint convergence at finite lists of times,
including the common initial profile.

For tightness we give details of the moment bound. For a single
run let $H_u(i)=h_u(i)-\rho i+\chi u$. The mean current across
the origin per unit time is $\chi$, so $\E H_u(i)=0$. For $T\ge1$
and $|z-\alpha T|\le1$ with $z\in\Z$,
\begin{equation}\label{eq:LS}
 \PP\{|H_T(z)|>rT^{1/3}\}\le C e^{-c r^{3/2}},
 \qquad 1\le r\le T^{2/3}.
\end{equation}
Indeed, reflect the process about the cut at zero, mapping site
$i$ to $1-i$. In \cite[Theorem 2.4, (2.12)]{LS} the left and right
rates are then $L=1+v$ and $R=v$, the density is $\rho$, and
the observed cut is $-z$ within one of $(2\rho-1)T$. Reflection
reverses the sign of the current, which in the original process
is $-h_T(z)$. Both terms of their bound give \eqref{eq:LS}.
The contribution of $|H_T(z)|>T$ to any fixed moment is
exponentially small for large $T$, by Cauchy--Schwarz at the
endpoint of \eqref{eq:LS} and the crude bound
$|H_T(z)|\le C(1+T)+N_T$, where $N_T$ counts attempts across
zero. Consequently $\|H_T(z)\|_q\le C_q T^{1/3}$ for every
$q\ge2$.

For each fixed time the slopes have law $\pi_\rho$. Thus the
$L^q$ norm of a centred spatial increment of length $\ell$ is
at most $C_q|\ell|^{1/2}$, also for the linear interpolation
(use the slope bound for $|\ell|<1$). For integer $u<u'$,
the increment from a cut at $u$ to a cut displaced by
$\lfloor\alpha(u'-u)\rfloor$ at $u'$ has the law of the
corresponding increment from the origin, by stationarity of the
slopes and translation invariance. Rounding the starting cut and
adjusting the endpoint costs a bounded amount in $L^q$.
After scaling, these estimates give
\begin{equation}\label{eq:kol}
 \|\widehat Z_n(t,x)-\widehat Z_n(t',x')\|_q
 \le C_q\big(|t-t'|^{1/3}+|x-x'|^{1/2}\big).
\end{equation}
For points on opposite branches go through time zero at fixed
space. For points inside one time mesh interval the linear
interpolation gives the same estimate, and in general there
are at most two partial intervals in addition to a mesh increment.

Taking $q>6$ gives tightness and bounded $q$-th moments of the
supremum on compact rectangles by the two-parameter Kolmogorov
estimate. Explicitly, at dyadic level $l$ the $L^q$ norm of the
largest neighbouring increment is $O(2^{(2/q-1/3)l})$, summable
over $l$, and the field vanishes at $(0,0)$. Together with
\cref{lem:mesh} this identifies the limit by the finite-time
laws. Local uniform convergence and Hausdorff convergence of the
sets of triples give convergence of the minima in distribution.
The supremum bound gives convergence of expectations.
\end{proof}

\section{A stationary measure for heights}\label{sec:cycle}

Fix $R\ge2$ and allow jumps with $1\le |k|\le R$. For estimates we
work on a cycle of length $L=\lceil n^{10}\rceil$ with periodic
occupations. Lift the heights to $\Z$ by $h(i+L)=h(i)+N$, where
$N$ is the total number of particles. Apply each height update
on all translates by $L$. We will only use $L$ sufficiently large.

This change has negligible effect on \eqref{eq:min} and on the
supremum bounds of \cref{prop:nearest} in any fixed window.
Couple the initial slopes and clocks to agree on a fundamental
interval centred at zero, with independent sets of clocks for
the two runs. For a discrepancy at a relevant cut before time
$Cn^3$, there must be a sequence of time-ordered clocks from
the seam to within $O(n^3)$ of the origin, with at least $cL$
steps of bounded length. Its probability is at most
\[
 CL\sum_{j\ge cL}\frac{(C'n^3)^j}{j!}.
\]
Indeed there are boundedly many choices per step, and ordering
the clock times gives the factorial. This bound decays faster
than any inverse power of $n$ for bounded rates. With anchor zero
all relevant heights have maxima bounded by $O(n^3)$ plus the
clock count at the origin up to time $Cn^3$ on each branch.
This also proves the replacement in fixed moments.

Now integrate over the vertical origin. On the cycle use the measure
\begin{equation}\label{eq:nu}
 \nu=\pi_\rho^{(L)}\otimes
      \frac{\text{counting measure on }h(0)\in\Z}{\sigma n},
\end{equation}
where $\pi_\rho^{(L)}$ is product measure on the $L$ occupations.
The anchor can equivalently be taken at any cut. Denote by
$\G_p$ the generator
\[
 \G_p w(h)=\sum_{i,k}p_k\,\eta_i(1-\eta_{i+k})
                [w(h^{i,i+k})-w(h)] ,
\]
where $i$ runs over a period and the superscript implements the
jump. For nonnegative rates $\nu$ is invariant and the adjoint has
rates $\check p_k=p_{-k}$. Indeed, each exchange with its anchor
shift preserves weights, and the incoming minus outgoing count for
a fixed offset is $\sum_i(\eta_{i+k}-\eta_i)=0$. The transpose
identity for the bilinear pairing extends to complex rates.

\subsection{Block estimates}
For a block $I$ of $m<L$ consecutive occupation sites, retain its
particle count, the outside slopes and the height at the left cut.
We call all permutations of the slopes in $I$ a fibre.
The conditional distribution is uniform, also for blocks across
the seam. Write $h_I^+$ for the highest arrangement (particles first)
and $h_I^-$ for the lowest (holes first) and set
\[
 \Omega_I w(h)=w(h_I^+)-w(h_I^-),\qquad
 \osc_I w(h)=\max_{h',h''\text{ in the fibre}}|w(h')-w(h'')|.
\]
We order heights pointwise on the lift within each class of fixed
$N$. For increasing real $w$, $\Omega_Iw=\osc_Iw$. For nonnegative
rates define
\[
 \D_p(w)=\tfrac12\sum_{i,k}p_k\int
     \eta_i(1-\eta_{i+k})|w(h^{i,i+k})-w(h)|^2\dn .
\]
Write $\D$ for the form with rate one to the right only.
For $w\in L^2(\nu)$,
$-\operatorname{Re}\int\overline w\,\G_p w\dn=\D_p(w)$.

\begin{lemma}\label[lemma]{lem:sector}
For $2\le m<L$, summing over translates,
\begin{equation}\label{eq:block}
 \sum_{|I|=m}\int(\osc_I w)^2\dn\le C^m\D(w).
\end{equation}
For each $p$ as in \eqref{eq:rates}, and $L$ sufficiently large,
\begin{equation}\label{eq:forms}
              c_p\D\le\D_p\le C_p\D .
\end{equation}
For $a\in\C^{2R}$ with $\sum_k k a_k=0$,
\begin{equation}\label{eq:sector}
 \left|\int v\,\G_a w\dn\right|
 \le C_R |a|\sum_{|I|=R+1}\int\osc_I v\,\osc_I w\dn
 \le C'_R |a|\sqrt{\D(v)\D(w)} .
\end{equation}
Here $|a|=\sum_k|a_k|$. Estimate \eqref{eq:sector} holds for
$v,w\in L^2$. It also holds when $w$ differs from a vertical
half-line indicator by a function in $L^1\cap L^\infty$ and
$v$ belongs to $L^2$ or is bounded with finite energy.
\end{lemma}
\begin{proof}
Connect two arrangements by a simple path of at most $m^2$
adjacent exchanges. Cauchy--Schwarz bounds their squared difference
by $m^2$ times the sum of squared differences along the path.
Summing over all edges of the fibre costs at most $2^m$ times the
conditional average of the sum over adjacent bonds. A bond lies
in at most $m$ blocks. This proves \eqref{eq:block} and hence the
upper bound in \eqref{eq:forms}.

By the gcd condition, choose a fixed simple path from 0 to 1
using offsets in $\supp p$ and their negatives. Exchange along
its edges and then back along all but the last edge. This
transposes the endpoints and restores every intermediate
occupation. On a lifted interval containing the path it gives
exactly the required height change, since the height at the left
cut stays fixed. Each unrestricted exchange (identity on equal
slopes) is a measure-preserving involution whose squared difference
integral is twice that for either orientation. Apply Cauchy--Schwarz
to the word of exchanges and sum over translates. This proves the
lower bound with a constant depending only on that path and lower
bounds for the rates used on it.

For \eqref{eq:sector}, subtract from each directed jump generator
the sum of unit directed jump generators along its interval, in
the direction of the jump. This difference has zero row and column
sums on each containing fibre. Indeed, the incoming minus outgoing
count for $i\to j$ is $\eta_j-\eta_i$, and the unit counts telescope.
After summing translates, the remaining unit jumps have equal
coefficients to the left and right by the drift constraint.
Each such symmetric pair also has both sums zero. On each fibre
one may now subtract a constant from each of $v,w$ separately.
Enlarging the intervals to $R+1$ sites proves the first bound, and
\eqref{eq:block} proves the second. For the stated half-line
indicators, all jump differences have bounded vertical support at
fixed $L$. In the second case $\G_a w\in L^1\cap L^2$, so the
pairing with either kind of $v$ is integrable. In particular
$\int\G_a w\dn=0$ for such $w$.
\end{proof}

\section{Thresholds and uniform analytic estimates}\label{sec:analytic}

Write $\mathcal P_{p,\nu}$ for the two-run law integrated against
\eqref{eq:nu}. In increasing signed microscopic time $s$ it is a
single chain with rates $\check p$ on $s<0$ and $p$ on $s>0$,
by adjunction. The height at negative time $s$ is that of the
first run after $|s|$ units of evolution. In particular the
marginal at every time is $\nu$.

Fix an array as in \cref{sec:nearest} and define
\[
 c_j=\left\lceil \epsilon(\rho i_j-\chi |s_j|)+\sigma n a_j\right\rceil,
 \qquad T_j(h)=\ind_{\{\epsilon h(i_j)\ge c_j\}},\qquad
 \tau(h)=\ind_{\{\epsilon h(0)\ge0\}}.
\]
Combine all simultaneous tests into one product $T_s$ at each
distinct observation time $s$. Time zero is always an observation.
Consider
\begin{equation}\label{eq:F}
 F_n(p)=\int\left(\prod_s T_s(h_s)-\tau(h_0)\right)\dd\mathcal P_{p,\nu}.
\end{equation}
The difference is integrable. Indeed, start with anchor zero
and translate the path by an integer $l$. The product then tests
$\epsilon l\ge\max_j(c_j-\epsilon h_{s_j}(i_j))$ and the reference
tests $\epsilon l\ge0$. Summing the difference over $l$ gives
\begin{equation}\label{eq:Fmin}
 F_n(p)=\E_p^{(L)}\min_j\frac{\epsilon h_{s_j}(i_j)-c_j}{\sigma n}
        =\E_p M_n+o(1).
\end{equation}
Here $\E_p^{(L)}$ uses the anchored cycle. The rounding error
is at most $1/(\sigma n)$, independently of the array size.
The same calculation shows that for any nonempty subcollection
the integral of its product minus the full product is bounded by
the expected range of the rounded observations.

\subsection{Duhamel's formula}
Between successive observations let $f_s$ be the conditional
probability of passing all earlier tests given the height at $s$,
and $g_s$ the analogous probability for all later tests. Starting
from the leftmost product, evolve $f$ by the transposed generator
and multiply by the intervening tests. Starting from the rightmost
product, evolve $g$ in reverse chronological order by the original
generator, with the same multiplication rule. Both descriptions
use positive elapsed time along their own evolution. For a drift-zero
direction $a$, put $a(s)=\check a$ for $s<0$ and $a(s)=a$ for $s>0$.
Then
\begin{equation}\label{eq:duhamel}
 \partial_a F_n(p)=\int\dd s\int f_s\,\G_{a(s)}g_s\dn .
\end{equation}
All time integrals from now on sum over the open intervals between
successive observations.

Here is a justification that also defines the holomorphic extension.
At fixed $n,L$ the generators are bounded on $L^1,L^2,L^\infty$
of $\nu$. Every nonempty product of tests lies in
$\tau+(L^1\cap L^\infty)$, and $\G_p\tau$ has bounded vertical
support. The exponential $P_t^p=\exp(t\G_p)$ preserves this affine
space for complex rates, since
\[
  P_t^p\tau-\tau=\int_0^t P_r^p\G_p\tau\dd r .
\]
Multiplication by a test preserves it as well. All these evolutions
are entire in the rates after subtracting $\tau$. In \eqref{eq:F}
evolve the product and the single reference test separately to
the earliest time and integrate their difference. The derivative
of the propagated reference integrates to zero by
\cref{lem:sector} and preservation of the integral on $L^1$.
Differentiating each semigroup in the product inserts $\G_{a(s)}$
at time $s$. This gives an integrable factor, so transposing
the preceding operators gives \eqref{eq:duhamel}. In particular
no integral of an isolated vertical half-line is needed.

For $2\le m<L$ set
\begin{equation}\label{eq:A}
 A_{m,n}(p)=\int\dd s\sum_{|I|=m}
                  \int\Omega_I f_s\,\Omega_I g_s\dn .
\end{equation}
Both differences are linear, with no complex conjugation.
These functions are entire too, since the differences of the
affine parts lie in $L^2$ and the fibre maps are bounded on $L^2$
at fixed $m$.

\subsection{An estimate independent of the number of observations}

\begin{lemma}\label[lemma]{lem:energy}
At $p^*=p^{(1)}$ the two evolutions satisfy
\begin{equation}\label{eq:energy}
 \int\big(\D(f_s)+\D(g_s)\big)\dd s\le C
\end{equation}
with $C$ depending only on $\rho$ and the compact set containing
the triples.
\end{lemma}
\begin{proof}
Let $w$ be either evolution and write $r$ for time in its direction
of propagation. On an interval of evolution with rates $q$, define
$V(w)=\int w(1-w)\dn$. Since $0\le w\le1$ and $w-\tau\in L^1$,
this is finite. The generator product rule and invariance applied
to $w(1-w)$ give
\begin{equation}\label{eq:variance}
 \frac{\mathrm d}{\mathrm dr}V(w_r)=2\D_q(w_r).
\end{equation}
At multiplication by a test $T$ the drop in $V$ is
$\int(1-T)w(1-w)\dn\le\int(1-T)w\dn$.

List the tests in propagation order as $T^{(1)},\ldots,T^{(k)}$,
viewed also as indicators along the path. The first variance
is zero. The sum of all the upper bounds for the drops is exactly
\[
 \int\sum_{j=2}^k
   \left(\prod_{i<j}T^{(i)}\right)(1-T^{(j)})\dd\mathcal P_{p^*,\nu}
 =\int\left(T^{(1)}-\prod_{i=1}^k T^{(i)}\right)\dd\mathcal P_{p^*,\nu}.
\]
This is the first failure decomposition, valid in either order.
After the final multiplication, $0\le w\le T^{(k)}$ and hence
$w(1-w)\le T^{(k)}-w$. Its integral is bounded by the same
expression with $T^{(k)}$ in place of $T^{(1)}$. Both bounds are
uniform by the range estimate following \eqref{eq:Fmin} and
\cref{prop:nearest}. Sum \eqref{eq:variance} over the intervals
and use \eqref{eq:forms}.
\end{proof}

\begin{proposition}\label[proposition]{prop:normal}
There is a connected open set $U$ in the complex hyperplane
$\sum k p_k=1$ containing all the real kernels in
\eqref{eq:rates}, on which, locally uniformly,
\begin{equation}\label{eq:uniform}
 |F_n(p)|\le C,\qquad
 \int\big(\D(f_s)+\D(g_s)\big)\dd s\le C,\qquad
 |A_{m,n}(p)|\le C^m\quad(2\le m<L).
\end{equation}
These bounds hold for all sufficiently large $n$ on each compact
subset, with a common constant for the observation arrays above.
\end{proposition}
\begin{proof}
For a real kernel $p$ in \eqref{eq:rates}, \cref{lem:sector} gives
a complex ball about $p$ in the hyperplane such that for $z$ in
this ball and $u\in L^2(\nu)$,
\[
 -\operatorname{Re}\int \overline u\,\G_z u\dn
 \ge \D_p(u)-C_R|z-p|\D(u)\ge c\D(u).
\]
The same holds for $\check z$. The union of the balls is connected,
since each centre is joined to $p^*$ by a segment of real admissible
kernels. Take this union for $U$.

Compare a test evolution $w_z$ directly to the reference evolution
$w_*$ at $p^*$. Their difference $u=w_z-w_*$ is in $L^2$, starts
at zero, and contracts in norm at each multiplication. On a stretch
of evolution, suppressing the possible reversal of both generators,
\[
 u'=\G_z u+\G_{z-p^*}w_* .
\]
The second generator has zero drift. By \eqref{eq:sector} and the
preceding coercivity estimate,
\[
 \frac{\mathrm d}{\mathrm dr}\|u\|_2^2
 \le -2c\D(u)+C_R |z-p^*|\sqrt{\D(u)\D(w_*)}
 \le -c\D(u)+C\D(w_*).
\]
Summing gives the energy bound at $z$ by \cref{lem:energy}.
This argument works even when the centre has zero rates.

Now \eqref{eq:block} and Cauchy--Schwarz give the bound on $A_{m,n}$.
Equations \eqref{eq:duhamel} and \eqref{eq:sector} give a locally
uniform bound on all unit directional derivatives of $F_n$.
Its value at $p^*$ is bounded by \eqref{eq:Fmin}. Integrating the
derivative along paths from $p^*$ and using finite covers of
compact subsets proves the remaining bound.
\end{proof}

By the normal family theorem and diagonal extraction we may pass
from any subsequence to one on which
\begin{equation}\label{eq:limits}
 F_n\longrightarrow F,\qquad A_{m,n}\longrightarrow A_m
 \quad(m\ge2)
\end{equation}
locally uniformly on $U$, with all derivatives of fixed order.
For each fixed $m$ we only need the tail of the sequence where
$m<L$. The bounds $|A_m|\le C^m$ hold on the same compact sets
for every $m$.

\clearpage
\section{An order-preserving coupling}\label{sec:coupling}

We now work with real rates satisfying, for both signs,
\begin{equation}\label{eq:cone}
 p_{\pm l}\ \ge\ \sum_{k=l+1}^R(k-l+1)p_{\pm k},
 \qquad 1\le l<R,
\end{equation}
with strict inequality for $l=1$. The condition is invariant under
reversal. Throughout this section and the next, constants are uniform
under an upper bound on the rates and a positive lower bound on
the two slacks at $l=1$. In particular, no lower bound on any
long-jump rate is required.

\begin{lemma}\label[lemma]{lem:order}
Under \eqref{eq:cone}, including the strict inequalities at length
one, there is a Markov coupling of every ordered pair of heights
that preserves their order.
\end{lemma}
\begin{proof}
Write $H\ge h$ for the upper and lower height. A legal right jump
$i\to j$ of $H$ would break the order precisely if $H$ and $h$
touch at some cut in $[i,j-1]$. Let $l,r$ be the first and last
such cuts. Pair the jump with the right jump
\begin{equation}\label{eq:short}
                         l\ \longrightarrow\ r+1
                 \quad\text{in }h .
\end{equation}
See \cref{fig:short} for an example.
At $l$ the lower occupation is one. If $l=i$, this follows from
contact and the upper occupation one. If $l>i$, the gap drops
from one to zero there, so the occupations are zero above and
one below. Similarly at $r+1$ the lower occupation is zero, and
if $r+1<j$ the upper occupation there is one. Thus the lower jump
is legal. It lowers the path at every contact affected by the upper
jump. At the other cuts affected only by the upper jump there was
a gap of at least one.

A given lower jump of length $b'$ can be requested by at most
$k-b'+1$ upper jumps of length $k>b'$, by interval containment.
If any such shortening occurs, the identical upper jump is
illegal, by the occupations at the shortened end just computed.
Consequently the sum of all requests is at most the available rate
$p_{b'}$, either from the identical jump alone or by
\eqref{eq:cone}. Pair each dangerous upper jump at its full rate.
Apply the same construction to dangerous left jumps of the lower
path, using the order-reversing particle-hole map
$h(i)\mapsto i-h(i)$. These two allocations use disjoint directions.
Run all remaining rates separately. This gives the correct marginals
and preserves order. The construction uses lifted intervals, so it
applies across the seam as well.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.79cm,y=0.48cm,font=\small,
 upper/.style={draw=ink,line width=1.6pt,line join=round},
 lower/.style={draw=clay,line width=1.1pt,dash pattern=on 4pt off 2pt,line join=round}]
 \foreach \u/\name in {0/Before,10/After}{
   \begin{scope}[shift={(\u,0)}]
     \node at (4,1.95) {\name};
     \foreach \i in {0,...,8}{
       \draw[black!15] (\i,1.25)--(\i,-3.25);
       \node[below,font=\footnotesize] at (\i,-3.25) {$\i$};
     }
     \draw[black!30] (0,0)--(8,0);
   \end{scope}
 }
 \draw[upper] (0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(6,0)--(7,1)--(8,0);
 \draw[lower] (0,0)--(1,-1)--(2,0)--(3,-1)--(4,0)--(5,-1)--(6,0)--(7,-1)--(8,0);
 \foreach \i in {2,4,6} \fill (\i,0) circle[radius=2pt];
 \begin{scope}[shift={(10,0)}]
   \draw[upper] (0,0)--(2,-2)--(3,-1)--(4,-2)--(5,-1)--(6,-2)--(8,0);
   \draw[lower] (0,0)--(2,-2)--(3,-3)--(4,-2)--(5,-3)--(6,-2)--(8,0);
   \foreach \i in {2,4,6} \fill (\i,-2) circle[radius=2pt];
 \end{scope}
\end{tikzpicture}
\caption{Matching a jump from site 1 to site 8. The plots show
$2H(i)-i$ (solid) and $2h(i)-i$ (dashed) against the cut $i$.
The affected contacts are at cuts 2, 4 and 6. The lower particle
jumps from site 2 to site 7, so both paths fall at cuts 2 through 6.
At cuts 1 and 7 only the upper path falls, closing the gap.}
\label{fig:short}
\end{figure}

Fix an occupation block $I$ of length $m$ with $2m<L$. Write
$\G^I$ for the generator retaining only jumps whose \emph{closed}
interval of occupation sites misses $I$ on the cycle, and
$Q_a^I=\exp(a\G^I)$. Write $P_a$ for the full semigroup in this
section. The retained clocks act independently of the permutation
inside $I$ and commute with putting $I$ in either extreme arrangement.
In particular
\begin{equation}\label{eq:commute}
                      \Omega_I Q_a^I=Q_a^I\Omega_I .
\end{equation}

\begin{lemma}\label[lemma]{lem:grow}
For bounded increasing $w$,
\begin{equation}\label{eq:retain}
          Q_a^I\Omega_I w\ \le\ e^{Cma}\Omega_I P_a w
              \qquad(a\ge0).
\end{equation}
If $H,h$ in the same $I$-fibre differ by one increasing adjacent
exchange, $H\ge h$, then for every $\delta>0$,
\begin{equation}\label{eq:grow}
 P_\delta w(H)-P_\delta w(h)
       \ \ge\ c_{m,\delta}\,(Q_\delta^I\Omega_I w)(h),
       \qquad c_{m,\delta}>0 .
\end{equation}
\end{lemma}
\begin{proof}
For an ordered pair in a common fibre, every retained legal jump
is matched identically by the coupling in \cref{lem:order}.
Indeed there is contact throughout its interval. A shortened match
using a retained jump would require different occupations at one
of its endpoints. Thus, as long as the pair remains in a common
fibre, use independent exterior clocks and one additional clock
of rate $Cm$ to sample the remaining coupled transitions, allowing
null transitions. The rate bound follows by counting the intervals
that meet $I$. If a transition leaves the common fibre, continue
with the order coupling. Starting at the two extremes and asking
for no additional ring up to time $a$ gives \eqref{eq:retain}.
On every other event the difference of tests is nonnegative.

We describe a sequence of internal moves from the adjacent pair
to the two extremes. A valley flip $01\to10$ raises the upper
height at a single cut. A peak flip $10\to01$ lowers the lower
height. At a strict gap, either legal flip can be run on its own
at a rate at least the corresponding length-one slack. Indeed,
the matching unit move in the other path would be safe on its own,
and all requests from longer jumps together leave this slack.
The same bound holds at contact if the other path lacks the
same flip. Each of the selected flips only increases the gap.

Initially the gap is strict at one interior cut. Suppose it is
strict on a consecutive interval of cuts and zero elsewhere.
At the contact just to the left, if interior, the next occupations
are one above and zero below. The occupation entering the contact
is common. If it is zero, flip the upper valley, and if it is one,
flip the lower peak. At the contact just to the right, the entering
occupations are zero above and one below. A common next occupation
one allows the upper valley flip, and zero allows the lower peak
flip. Each step extends the interval by one cut. Once the gap is
strict at every interior cut, use the same individual flips to
sort the upper path to all particles first and the lower to all
holes first.

The sequence has length $d\le C_0m^2$ and stays in a common
fibre under every exterior history. If the slack bound is $\kappa$,
the conditional probability, given the exterior clocks, of just
these additional transitions in $[0,\delta]$ is at least
$e^{-Cm\delta}(\kappa\delta)^d/d!$. Take the minimum over the
allowed $d$. On this event the test difference is precisely the
extreme difference in the evolved exterior. This proves
\eqref{eq:grow}.
\end{proof}

\section{From adjacent swaps to blocks}\label{sec:blocks}

On the set \eqref{eq:cone}, $f_s,g_s$ are both increasing if
$\epsilon=1$, and both decreasing if $\epsilon=-1$, by
\cref{lem:order} and the positivity of the tests. In estimates
of their products of differences we may replace both by their
negatives in the decreasing case. Thus $A_{m,n}\ge0$ and
\begin{equation}\label{eq:derivs}
 \partial_e F_n=-\tfrac12 A_{2,n},\qquad
 |\partial_a F_n|\le C_R|a| A_{R+1,n},\qquad
 e_1=e_{-1}=1,\quad e_k=0\ (|k|>1).
\end{equation}
Here $a$ has zero drift. The first identity follows by pairing
the two orientations of each adjacent exchange in
\eqref{eq:duhamel}. On a two-site fibre its product of differences
is $\Omega_I f_s\,\Omega_I g_s$ at either arrangement. The second
estimate is the local inequality in \eqref{eq:sector}.

\begin{proposition}\label[proposition]{prop:transfer}
For the limits in \eqref{eq:limits} on the above set of real kernels
and every $m\ge2$, there exist $C_m,\delta_m>0$ such that
\begin{equation}\label{eq:transfer}
 0\le A_m\le C_{m,\delta} A_2+
       \sum_{j\ge1}(C_m\delta)^j A_{m+2Rj},
 \qquad 0<\delta<\delta_m .
\end{equation}
The constants can be taken uniformly on a compact subset with
the stated slack bounds. Only $C_{m,\delta}$ may diverge as
$\delta\downarrow0$.
\end{proposition}

\begin{proof}
Fix $0<\delta\le1/2$. Between consecutive observation times
there is at least one microscopic time unit. Split each such
interval at its midpoint. On either half one of the two functions
has evolved for time $t\ge\delta$ from its last multiplication.
After the common sign choice denote this function by $P_t w$
and the other by $v$. Both are increasing. The argument works
with either orientation of the rates. At the current time put
\[
 V_m=\sum_{|I|=m}\int \Omega_I v\,\Omega_I P_t w\dn ,
 \qquad A_{m,n}=\int V_m\dd s .
\]

\paragraph{The contribution with no internal jump.}
Let $J_0=I$ and enlarge by $jR$ sites on each side to obtain
$J_j$, of length $m_j=m+2Rj$. We only use $2m_j<L$.
By Duhamel's formula and \eqref{eq:commute},
\begin{equation}\label{eq:first}
 \Omega_I P_t w\le Q^I_\delta\Omega_I P_{t-\delta}w
     +Cm\int_0^\delta Q^I_a\Omega_{J_1}P_{t-a}w\dd a .
\end{equation}
In fact the omitted generator $\G-\G^I$ has total rate at most
$Cm$, and at either extreme its jumps stay in the original
$J_1$-fibre. The difference of its two values is bounded by
twice that rate times the larger block oscillation.

Multiply by $\Omega_I v$. On a fibre choose a path
$h^0=h_I^-,h^1,\ldots,h^d=h_I^+$ of increasing adjacent
exchanges. The first term on the right of \eqref{eq:first}
is constant on this fibre. For each increment of $v$ along the
path use \eqref{eq:grow} with the same adjacent pair to obtain
\[
 \Omega_I v\, Q^I_\delta\Omega_I P_{t-\delta}w
 \le c_{m,\delta}^{-1}
     \sum_{l=1}^d [v(h^l)-v(h^{l-1})]
                   [P_t w(h^l)-P_t w(h^{l-1})].
\]
The product in each summand is the product on that two-site
block at $h^{l-1}$. It is nonnegative, and its value there is
at most $2^m$ times its conditional mean. Since $d\le m^2$
and each bond lies in at most $m$ blocks, integration and summation
bound this contribution by $C_{m,\delta} V_2$.

\paragraph{The exterior during the short interval.}
The integral in \eqref{eq:first} contains $Q^I_a$ acting on
a difference over a larger block. To keep its small factor
$\delta$ we compare exterior semigroups on successive blocks.
Define
\[
 U_j(a)=Q^I_a\Omega_{J_j}P_{t-a}w,\qquad j\ge1,\quad 0\le a\le\delta .
\]
We claim that
\begin{equation}\label{eq:iterate}
 U_j(a)\le e^{Cm_j a}\Omega_{J_j}P_t w+
   Cm_j\int_0^a e^{Cm_j(a-b')} U_{j+1}(b')\dd b' .
\end{equation}
Use the identity
\[
 Q^I_a=Q^{J_j}_a+
   \int_0^a Q^I_{b'}(\G^I-\G^{J_j}) Q^{J_j}_{a-b'}\dd b'.
\]
The first term is bounded using \eqref{eq:retain}. In the integral,
the difference generator consists of the jumps missing $I$ but
meeting $J_j$. Drop its negative diagonal on the nonnegative
function to its right. At each state $h'$ reached by such a jump
from $h$, \eqref{eq:retain} and fibre inclusion give
\begin{align*}
 (Q^{J_j}_{a-b'}\Omega_{J_j}P_{t-a}w)(h')
 &\le e^{Cm_j(a-b')}(\Omega_{J_j}P_{t-b'}w)(h')\\
 &\le e^{Cm_j(a-b')}(\Omega_{J_{j+1}}P_{t-b'}w)(h).
\end{align*}
The total rate is at most $Cm_j$, proving \eqref{eq:iterate}.

\paragraph{Summation and the remainder.}
Iterating \eqref{eq:iterate} in \eqref{eq:first}, the coefficient
of $\Omega_{J_j}P_t w$ is bounded by
\begin{equation}\label{eq:factor}
 e^{Cm_j\delta}\frac{\delta^j}{j!}
       \prod_{i=0}^{j-1} Cm_i \ \le\ (C_m\delta)^j,\qquad j\ge1 .
\end{equation}
The exponential uses the sum of successive time differences,
at most $\delta$, and $m_i\le(m+2R)(i+1)$. For these terms
$\Omega_I v\le\Omega_{J_j}v$ and $J_j$ runs once over all translates
as $I$ varies. Thus their integrated products are bounded by
$(C_m\delta)^j A_{m_j,n}$.

Stop with $U_j$ unexpanded. The remaining integral over
$0\le a_j\le\cdots\le a_1\le\delta$ has the same bound
\eqref{eq:factor} on the total scalar weight. It suffices to bound
for each fixed $a\in[0,\delta]$ the integral
\begin{equation}\label{eq:remainder}
 \int\dd s\sum_{|I|=m}\int
    \Omega_I v\, Q^I_a\Omega_{J_j}P_{t-a}w\dn
             \ \le\ C_m' C^{m_j}.
\end{equation}
Indeed $\|Q^I_a\|_{2\to2}\le e^{Cma}$ by bounded perturbation of
the full contraction semigroup. Each of the $O_R(m)$ omitted
jump operators has bounded norm by the exchange change of variables.
Apply Cauchy--Schwarz over states, blocks and time, followed by
\eqref{eq:block}. The first factor uses the energy of $v$.
For the second, on each half-interval we have shifted $t$ to $t-a$.
The shifted times stay in their own observation interval, with
Jacobian of absolute value one. For a given evolution ($f$ or $g$)
the shifted pieces from different intervals are disjoint. Hence
both energy integrals are bounded by \eqref{eq:uniform}, with no
factor counting observations. This proves \eqref{eq:remainder}.

For fixed $j$ pass to the limits \eqref{eq:limits} with $L>2m_j$.
The residual bound $(C_m\delta)^j C_m'C^{m+2Rj}$ tends to zero as
$j\to\infty$ for sufficiently small $\delta$. This proves
\eqref{eq:transfer}.
\end{proof}

\section{Independence of the jump kernel}\label{sec:analyticend}

\begin{proposition}\label[proposition]{prop:minimum}
For every kernel satisfying \eqref{eq:rates} and every observation
array in \cref{sec:nearest},
\[
                         \E_p M_n\longrightarrow\E M .
\]
\end{proposition}
\begin{proof}
Fix any common subsequential limits from \eqref{eq:limits}.
We have $F(p^{(v)})=\E M$ for $v>0$ by
\cref{prop:nearest} and \eqref{eq:Fmin}. To extend this equality
transversely, take $v$ in a small open interval about one and put
\[
 p=p^{(v)}+\lambda a,\qquad a_{-1}=0,\qquad \sum_k k a_k=0 .
\]
Choose $a_k>0$ for $|k|\ge2$ with strict inequalities in
\eqref{eq:cone} at lengths $2,\ldots,R-1$ for $a$. Such choices
form a nonempty open set in these coordinates, by choosing them
from longest to shortest. The constraint determines $a_1$.
For each such direction the rates satisfy \eqref{eq:cone} for
all small $\lambda\ge0$, with uniform length-one slack.

Write $F(v,\lambda)$ and $A_m(v,\lambda)$ for the restrictions.
By \eqref{eq:derivs},
\begin{equation}\label{eq:induct}
 \partial_v F=-\tfrac12 A_2,\qquad
 |\partial_\lambda F|\le C_R|a| A_{R+1}
\end{equation}
on this real set. Constancy along $\lambda=0$ gives $A_2(v,0)=0$.
By \eqref{eq:transfer} and the exponential bounds on $A_l$,
letting $\delta\downarrow0$ gives $A_m(v,0)=0$ for all $m$.

Suppose the coefficients of orders $0,\ldots,k-1$ in $\lambda$
of every $A_m$ vanish identically on the $v$-interval. Then
\eqref{eq:induct} gives
$F(v,\lambda)-F(v,0)=O(\lambda^{k+1})$. In particular its
order-$k$ coefficient vanishes identically in $v$. Differentiating
that coefficient in $v$ shows that the order-$k$ coefficient of
$A_2$ vanishes as well.

Now divide \eqref{eq:transfer} by $\lambda^k$ and first send
$\lambda\downarrow0$ at fixed $\delta$. The term multiplied by
$C_{m,\delta}$ disappears. On a sufficiently small complex disc
in $\lambda$, the induction hypothesis and \eqref{eq:uniform}
give $|A_l(v,\lambda)/\lambda^k|\le C_k C^l$ by the maximum
principle, with radius independent of $l$. Thus the nonnegative
order-$k$ coefficient of $A_m$ is bounded above by
\[
                  C_k\sum_{j\ge1}(C_m\delta)^j C^{m+2Rj}.
\]
Letting $\delta\downarrow0$ proves the induction step.

All positive-order directional Taylor coefficients of $F$ therefore
vanish in an open set of transverse directions at each $p^{(v)}$.
They are polynomials in the transverse coordinates, so they vanish
in every such direction. Varying $v$ supplies the remaining
coordinate. Hence $F$ equals $\E M$ in a neighbourhood of $p^*$
and by holomorphic continuation on $U$. Every subsequence has
such a further subsequence, so \eqref{eq:Fmin} proves the result.
\end{proof}

\section{Space-time convergence and changes of input}\label{sec:finish}

\subsection{Recovering laws of extrema}
For a compact nonempty $D\subset\R^2$, choose a finite set $D_n$
of observation grid points converging to $D$ in Hausdorff distance.
For example, round the time of each point to the nearest mesh time
and then round the spatial cut on that row. For a finite list
$D^1,\ldots,D^l$ and one common sign $\epsilon$, write
\[
 U_{n,i}=\min_{D^i_n}\epsilon Z_n,\qquad
 U_i=\min_{D^i}\epsilon Z .
\]
We claim $(U_{n,i})_{i=1}^l\Rightarrow(U_i)_{i=1}^l$.
Assign threshold $a_i$ throughout the $i$th set and add the
central observation with threshold $-z$. The anchored central
height is zero. By \cref{prop:minimum}, for every $z\in\R$,
\[
 \E_p\min\{z,\min_i(U_{n,i}-a_i)\}
   \longrightarrow \E\min\{z,\min_i(U_i-a_i)\}.
\]
These functions of $z$ are concave. Their right derivatives are
the probabilities that every coordinate strictly exceeds $a_i+z$.
At differentiability points of the limit the derivatives converge,
by bounding them between left and right secant slopes. At $z=0$
it suffices that each $a_i$ avoid the atoms of $U_i$. Applying
this also to sublists gives the claimed joint convergence. We
have in particular obtained the finite-dimensional distributions
on rounded grid points by taking singletons.

\subsection{Controlling oscillations}
We use maxima and minima separately. Fix an integer $K\ge1$ and
$D=[-K,K]^2$. For each small $\gamma>0$ take a finite cover of
$D$ by closed rectangles $D^i$ of diameter at most $4\gamma$
such that any two points in $D$ at distance at most $\gamma$ lie
in a common rectangle. Choose a point $z_i\in D^i$ in each.
For $D_n^i$ take all grid points in the closed $c/n^2$-neighbourhood
of $D^i$, with $c$ large enough to include every vertex used to
interpolate at points of $D^i$. Include a rounded $z_{i,n}$ in
each set. Then
\[
 \max_i\left(\max_{D_n^i}Z_n-Z_n(z_{i,n})\right)
 \ \Rightarrow\ \max_i\left(\max_{D^i}Z-Z(z_i)\right)
\]
by the preceding argument with $\epsilon=-1$, including singleton
sets. The analogous statement for
$\max_i(Z_n(z_{i,n})-\min_{D_n^i}Z_n)$ follows with $\epsilon=1$.
Both limiting quantities tend to zero almost surely as
$\gamma\downarrow0$, by continuity of $Z$ on a fixed compact set.
The modulus of continuity of $\widehat Z_n$ on $D$ at distance
$\gamma$ is bounded by the sum of the two prelimit quantities,
since interpolation is by convex combinations. A union bound and
the closed-set bound for convergence in law give, for $\eta>0$,
\[
 \lim_{\gamma\downarrow0}\limsup_{n\to\infty}
 \PP_p\left\{\sup_{\substack{z,z'\in D\\ |z-z'|\le\gamma}}
        |\widehat Z_n(z)-\widehat Z_n(z')|>\eta\right\}=0 .
\]
The field vanishes at the origin. This proves tightness, and
the singleton limits identify the law since the interpolation
vertices approach each point. Thus $\widehat Z_n\Rightarrow Z$
locally uniformly. Restriction to the two branches proves joint
convergence of the common input and the two outputs under
$\pi_\rho$.

\subsection{The conditional law}
We finish the proofs of \cref{thm:main,thm:kernel}.
Under product input the laws of $(Y_n,K_n)$ are tight. Indeed,
tightness of the averaged output laws gives, for each $\delta>0$,
compact sets $C_j\subset\cX$ with
$\E K_n(C_j^c)\le\delta 2^{-2j}$, $j\ge1$. Except on an event of
probability at most $\delta$, $K_n(C_j^c)\le2^{-j}$ for all $j$,
a compact condition by Prokhorov's theorem.

Let $(B,K')$ be any subsequential limit. For bounded continuous
real functions $\phi$ on $\cY$ and $\Psi$ on $\cX$, the two-run
convergence and conditional independence give
\begin{equation}\label{eq:square}
 \E[\phi(B)(K'\Psi)^j]
   =\E[\phi(B)(K(B)\Psi)^j],\qquad j=1,2,
\end{equation}
where $\mu\Psi=\int\Psi\dd\mu$. Indeed for $j=2$ use the product
of the two output tests. Thus the conditional mean of $K'\Psi$
given $B$ is $K(B)\Psi$ and its conditional variance is zero.
Using a countable determining class gives $K'=K(B)$ almost surely.
The kernel is Borel by \eqref{eq:fp}, taking suprema over rational
$y$ and evaluating on a countable dense set. Outside the Borel
set of continuous inputs of at most linear growth assign it a
fixed value.

Under $r_n\dd\pi_\rho$, the law of $(Y_n,K_n)$ changes by weighting
the original configurations. For every event $A$,
\[
 \PP_{r_n}(A)\le M\PP_{\pi_\rho}(A)
                  +\int_{\{r_n>M\}}r_n\dd\pi_\rho .
\]
By \eqref{eq:UI} tightness transfers, and every subsequential limit
is absolutely continuous with respect to $\Law(B,K(B))$.
For the latter assertion apply the inequality to continuous
functions with values in $[0,1]$, pass to the two weak limits,
then approximate indicators of open sets from below and use
outer regularity on null sets. The limit is therefore supported
on the graph of $K$, and its input marginal is $\Law(f)$.
This proves the assertion about $(Y_n,K_n)$, including absolute
continuity of the limiting input law. Sampling any fixed number
of outputs from the conditional law gives the claimed joint
convergence, since $\mu\mapsto\mu^{\otimes j}$ is continuous
for weak convergence. The single-run assertion follows, and
\cref{lem:mesh} gives the last interpolation estimate.
\hfill$\square$

\end{document}